\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\id}[1]{\texttt{#1}}
\title{Formalizing the six-point reduction of the Erd\H{o}s--Ulam problem in Lean 4}
\author{Xiru An}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We describe a Lean 4 proof that no dense subset of the Euclidean plane
has rational pairwise distances. The proof follows Peilin Liu's
six-point construction and imports the strong Bombieri--Lang theorem
from OpenAI's Lean library. We isolate a polynomial vanishing statement
that connects the elementary geometry with the arithmetic of a double
cover. On the geometric side, a logarithmic ramification calculation on
a resolution supplies the general type hypothesis.
\end{abstract}

\section{Statement and sources}
Tao \cite{tao} and Shaffaf \cite{sh} independently related the
Erd\H{o}s--Ulam problem to the Bombieri--Lang conjecture.
We follow the reduction in Section~1 of Liu \cite{liu} and apply
OpenAI's formal theorem over finitely generated fields of
characteristic zero \cite{oai}. Our contribution is the formalization
and the verification of general type by an abstract resolution and
logarithmic ramification. Liu's proof uses an explicit resolution.
Here we treat the density question for rational distances. The stronger
classification of infinite sets in \cite{liu} lies outside our statement.

\begin{theorem}[\id{JSP196.erdos\_212\_neg}, \cite{code}]
There is no set $S\subseteq\C$ dense in the Euclidean topology such
that $|P-Q|\in\Q$ for every pair of distinct points $P,Q\in S$.
\end{theorem}

The declaration in \id{JSP196/Main.lean} negates the existence
statement for \href{https://www.erdosproblems.com/212}{Erd\H{o}s
problem 212}. The Lean predicate \id{Dense} refers to the usual
topology on $\C$. The pairwise condition asks that the real distance
belong to the range of the rational cast. The proof imports
\id{OAI.NumberTheory.Vojta.\allowbreak strong\_bombieri\_lang} as a proved theorem.
No Bombieri--Lang hypothesis is supplied by the caller.

\section{A polynomial vanishing criterion}
The declaration \id{JSP196.InterfaceI} separates the geometric argument
from the first and last steps of the proof. For a finitely generated
subfield $K$ of $\C$ and monic separable sextics $f,g\in K[T]$, it
asks for a nonzero $G\in K[Z,W]$ satisfying
\[
 (z,w,u)\in K^3,\quad u^2=f(z)g(w)
 \quad\Longrightarrow\quad G(z,w)=0.
\]
We first explain why this suffices. Suppose $S$ were dense with rational
pairwise distances. Choose six distinct $A_j\in S$, the first three
noncollinear. Let $K$ be generated over $\Q$ by $i$ and the real and
imaginary parts of the six points. Write $A_j=x_j+iy_j$ and $P=x+iy$.
Subtracting two squared distances gives
\[
 2(x_j-x_1)x+2(y_j-y_1)y
 =|A_j|^2-|A_1|^2+|P-A_1|^2-|P-A_j|^2 .
\]
For $P\in S$ the right side belongs to $K$, including when $P$ is an
anchor. The equations for $j=2,3$ are independent. Consequently $x,y$
and hence $P,\overline P$ belong to $K$.

Take $f(T)=\prod_{j=1}^6(T-A_j)$ and
$g(T)=\prod_{j=1}^6(T-\overline{A_j})$. Distinctness gives separability.
The rational product $u=\prod_{j=1}^6|P-A_j|$ satisfies
$u^2=f(P)g(\overline P)$. The criterion gives $G(P,\overline P)=0$
on $S$, and continuity extends this identity to $\C$. The polynomial
$G(X+iY,X-iY)$ thus vanishes on $\R^2$. Applying the univariate root
bound in each variable shows that it is zero. The substitution is
invertible over $\C$, contrary to $G\ne0$. This implication is proved
in \id{Elementary.lean} using Mathlib alone.

\section{General type of the surface}
Let $X$ be the closure of $u^2=f(z)g(w)$ in $(\PP^1)^3$, with projection
to $Q=\PP^1\times\PP^1$. The affine ring remains a domain after field
extension, since a simple zero of $f$ gives odd valuation of $f(z)g(w)$
over an algebraic closure. Thus $X$ is geometrically integral and
projective. Over the finite locus $f(z)g(w)\ne0$ the double cover is
\'etale, since $2u$ is a unit there.

Work over an algebraic closure of $K$. Let $B$ be the divisor on $Q$
formed by the six vertical and six horizontal lines at the roots.
Take a smooth projective resolution of $X$ with reduced inverse image
$D$ of this boundary a simple normal crossings divisor. Write
$\rho\colon V\to Q$ for the composite projection. The resolution can
be taken to be an isomorphism on the above \'etale locus. Logarithmic
ramification gives an effective divisor class
\[
 R=(K_V+D)-\rho^*(K_Q+B).
\]
The second inequality needed is $\rho^*B\geq 2D$. On the finite chart
the boundary equation pulls back to $u^2$. Near $z=\infty$, setting
$t=1/z$ gives
\[
 (t^3u)^2=(t^6f(1/t))g(w).
\]
The reversed polynomial has nonzero constant term. The same calculation
works in the other coordinate, using both rescalings at the corner.
Thus a local equation pulls back to a square up to a unit. Normality
makes the rational square root regular, and it vanishes along the
reduced inverse image. This proves the inequality.

Combining the two effective terms gives
\[
 2K_V=\rho^*(2K_Q+B)+2R+(\rho^*B-2D).
\]
The first term is big. Indeed $2K_Q+B$ has bidegree $(2,2)$ and the
map is dominant and generically finite. In the formal argument,
\id{Boundary.lean} constructs sections on the two factors from
$(dt)^2/f(t)$ and $(dt)^2/g(t)$. As sections allowing the simple poles at
the roots, they vanish to order two at infinity. The affine open of the
cover above finite points off the branch lines enters the pullback
argument in \id{Branch.lean} and \id{Chain.lean}. Hence $K_V$ is big,
as required for the application of strong Bombieri--Lang.

\section{Eliminating the third coordinate}
The imported theorem gives a proper closed subset $E\subset X$ outside
which there are only finitely many $K$-points. On the affine chart
choose a nonzero function $a+bu$ vanishing on $E$ there, with
$a,b\in K[Z,W]$. Its norm
\[
 G_0=a^2-b^2 f(Z)g(W)
\]
is nonzero since the affine ring is a domain and $u\mapsto -u$ is an
automorphism. It vanishes on the projections of all affine points in
$E$. Multiply $G_0$ by $Z-z_i$ for each of the finitely many remaining
affine $K$-points $(z_i,w_i,u_i)$. The product is nonzero and supplies
the required $G$. This is the final step of
\id{interfaceI\_of\_bombieriLang} in \id{Chain.lean}.

\section{Reproduction}
In a clean checkout of \cite{code}, with Git, Python 3 and elan, run
\begin{verbatim}
python3 scripts/fetch_openai.py
lake exe cache get
lake build
lake env lean Audit/Dependencies.lean
\end{verbatim}
The repository pins Lean 4.34.1, Mathlib and the OpenAI sources.
The recorded axiom report for the final theorem lists \id{propext},
\id{Classical.choice} and \id{Quot.sound}. The verification includes
the imported development as a dependency. The note does not supply
an independent proof of that input.

\paragraph{Use of AI.}
Anthropic's Claude, through Claude Code, assisted with the Lean
development under the author's direction. OpenAI Codex drafted this
exposition from the public sources. The formal checks apply to the
Lean declarations and do not certify the exposition.

\end{document}